\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Additive bases in finite abelian p-groups},pdfauthor={Ziyang Zhou}}
\newcommand{\F}{\mathbb F}
\newcommand{\ii}{\iota}
\newcommand{\ee}{\varepsilon}
\newcommand{\supp}{\operatorname{supp}}

\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\U}{\mathcal U}
\newcommand{\C}{\mathcal C}
\newcommand{\J}{\mathcal J}

\title{Additive bases in finite abelian $p$-groups\\via weighted Koszul complexes}
\author{Ziyang Zhou\\ Jimei University, Xiamen, Fujian, China\\ \texttt{hfllty0712@gmail.com}}
\date{}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\maketitle

\begin{abstract}
We prove the additive basis conjecture of Jaeger, Linial, Payan and Tarsi: any $2p-2$ bases of $\F_p^n$ contain $n(p-1)$ elements whose subset sums cover $\F_p^n$, even after $p-1$ arbitrary deletions. The same selection works under independent nonzero rescalings. For a finite abelian $p$-group $G$ of exponent $q$, any $2q+q/p-3$ direct-sum bases contain an additive basis of size $N_G=\sum_i(p^{s_i}-1)$ after up to $q-1$ deletions, where the cyclic factors have orders $p^{s_i}$. The number of bases depends only on $p$ and $q$. We prove that the signed subset-sum count is nonzero modulo $p$ at every target by studying a squarefree coefficient of a divided-power product in a layered weighted Koszul complex.
\end{abstract}

\noindent\textbf{Keywords.} Additive bases, finite abelian groups, divided powers, Koszul complexes.\\
\textbf{2020 Mathematics Subject Classification.} 11B13, 11B30, 05E40, 13D02.

\section{Introduction}
A multiset in a finite abelian group $G$ is an \emph{additive basis} if its subset sums fill $G$. We allow the empty sum and distinguish equal elements by their labels. Each label may be used at most once.

The additive basis conjecture of Jaeger, Linial, Payan and Tarsi~\cite{JLPT} asks whether a bounded number of linear bases of $\F_p^n$ always gives an additive basis, with the bound depending only on the prime $p$. Theorem~\ref{main} proves the conjecture with $2p-2$ bases, in every dimension, and allows up to $p-1$ arbitrary deletions.
\begin{thm}\label{main}
Let $p$ be prime and $n\ge1$. From the multiset union of any $2p-2$ linear bases of $\F_p^n$, delete at most $p-1$ arbitrary occurrences. The remaining multiset contains an additive basis of size $n(p-1)$ that stays an additive basis under arbitrary individual nonzero rescalings.
\end{thm}
In particular, the coefficients of any $p-1$ occurrences may be prescribed in advance in $\{0,1\}$. The deletion allowance is optimal for this number of bases. In dimension one take $2p-2$ copies of $1$ and delete $p$ copies. Only $p-2$ copies remain.

\subsection{Groups of prime-power exponent}
Fix a decomposition
\[
 G=\bigoplus_{i=1}^n\langle e_i\rangle,\qquad
 |e_i|=p^{s_i},\qquad k=s_1\ge s_2\ge\cdots\ge s_n\ge1.
\]
Put $q=p^k$ and $N_G=\sum_i(p^{s_i}-1)$. A \emph{direct-sum basis} consists of generators of nontrivial cyclic subgroups whose direct sum is $G$. For $(\Z/q\Z)^n$ these are precisely the module bases. Write $[v]$ for the basis element of $\F_p[G]$ indexed by $v$, so $[0]=1$, and put $\Sigma_G=\sum_{y\in G}[y]$.

\begin{thm}\label{group}
Delete at most $q-1$ occurrences from the multiset union of any $2q+q/p-3$ direct-sum bases of $G$. Among the remaining elements $v_a$ there is a set $J$ of $N_G$ labels such that
\begin{equation}\label{identity}
 \prod_{a\in J}([v_a]-1)=c\,\Sigma_G
 \quad\text{in }\F_p[G],\qquad c\in\F_p^\times.
\end{equation}
The selected elements form an additive basis. The same $J$ satisfies \eqref{identity}, possibly with a different nonzero scalar, after arbitrary changes $v_a\mapsto\lambda_a v_a+p w_a$ with $\lambda_a\in(\Z/q\Z)^\times$ and $w_a\in G$.
\end{thm}

Indeed, the coefficient of $[y]$ on the left of \eqref{identity} is
\[
 \sum_{\substack{I\subseteq J\\\sum_{a\in I}v_a=y}}(-1)^{|J|-|I|}.
\]
Thus every target has the same nonzero signed count modulo $p$. Setting $k=1$ gives Theorem~\ref{main}. The size $N_G$ comes from the top degree of the augmentation ideal. Smaller additive bases can exist, as the elements $1,2,4$ in $\Z/8\Z$ illustrate.

For example, let $G=(\Z/4\Z)^a\oplus(\Z/2\Z)^b$ with $a\ge1$ and $b\ge0$. After deleting any three labelled occurrences from any seven direct-sum bases, one can still select $3a+b$ labels whose $\{0,1\}$-subset sums cover $G$. Seven is independent of both $a$ and $b$.

For $m\ge2$, let $c(m)$ be the least number of module bases of $(\Z/m\Z)^n$ sufficient in every dimension without deletions, with value $\infty$ if no such number exists.
\begin{cor}\label{bounds}
For every prime power $q=p^k\ge3$,
\[
 q\le c(q)\le 2q+q/p-3.
\]
Also $c(2)=1$.
\end{cor}
\begin{proof}
The upper bound follows from Theorem~\ref{group}, and one binary basis suffices. For the lower bound we give a two-dimensional construction adapted from \cite[p.~204]{ALM} in a form valid for every $m\ge3$.
In $(\Z/m\Z)^2$, take $m-1$ free-module bases consisting of $m-3$ copies of $\{(1,0),(0,1)\}$, one copy of $\{(1,0),(1,1)\}$, and one copy of $\{(0,1),(-1,1)\}$. Any $\{0,1\}$-subset sum has the form $(c_1+a-b,\; c_2+a+b)$ with $0\le c_1,c_2\le m-2$ and $a,b\in\{0,1\}$. If $c_2+a+b\equiv 0\pmod m$, then either $c_2=a=b=0$ (so the first coordinate is $c_1\le m-2$) or $c_2+a+b=m$, which forces $c_2=m-2$ and $a=b=1$ (so $a-b=0$ and the first coordinate is again $c_1\le m-2$). Hence $(m-1,0)$ is missed.
\end{proof}

\subsection{Related work and proof strategy}
Alon, Linial and Meshulam \cite{ALM} obtained an $O(p\log n)$ bound for $n\ge2$ and developed a permanent-based approach. The problem is connected with group connectivity and graph flows \cite{JLPT}, and with coset coverings and the Alon--Jaeger--Tarsi problem on non-vanishing linear maps \cite{AT,Szegedy}. De Quehen and Hatami \cite{DH} studied a related covering problem in finite abelian groups. Nagy, Pach and Tomon \cite{NPT} proved the weak additive basis conjecture for $p\ge5$, in which coefficients are required to be nonzero but need not belong to $\{0,1\}$. More recently, Yu \cite{Yu} established that four bases suffice when $p=3$.

Keevash~\cite[Theorem~1.1]{Keevash} obtains the same prime-field bound and selection size by bounding the permanent rank via common annihilators; his paper also treats coefficient lists. Here we obtain deletion tolerance and rescaling stability, and extend the subset-sum theorem to finite abelian $p$-groups.

The permanent method in \cite{ALM,YuI,YuII,Yu} leads to products of linear forms in a commutative algebra with square-zero variables. For a cyclic factor of order $p^s$ we need a divided power of degree $p^s-1$. The distinction matters already for $s=2$, since the ordinary $p$th power of every linear form vanishes.

Our argument uses the base-$p$ digits of $p^s-1$. Each digit contributes a power of a form of degree $1,p,\ldots,p^{s-1}$. A change of basis at one degree introduces terms involving the lower degrees. Keeping all of them in the differential allows us to remove these terms by conjugation. The second ingredient is a grading in which passing from one complex to the next preserves a cohomology bound.

Section~\ref{reduction} reduces both theorems to a support criterion. Sections~\ref{complex}--\ref{recovery} prove the criterion. Section~\ref{applications} treats coefficient lists and bounded multiplicities.

\section{From subset sums to a support criterion}\label{reduction}
\subsection{The coefficient in the group algebra}
Put $z_i=[e_i]-1$. In characteristic $p$ we have $z_i^{p^{s_i}}=0$. Since the $z_i$ generate the algebra and the dimensions agree,
\[
 \F_p[G]\cong\F_p[z_1,\ldots,z_n]/(z_i^{p^{s_i}}:1\le i\le n),
 \qquad \Sigma_G=\prod_i z_i^{p^{s_i}-1}.
\]
The second identity follows by multiplying the geometric sums
$\sum_{b=0}^{p^{s_i}-1}(1+z_i)^b=z_i^{p^{s_i}-1}$, first computed in the polynomial ring. Thus the augmentation ideal $I=(z_1,\ldots,z_n)$ satisfies $I^{N_G+1}=0$.

Write $v_a=\sum_i c_{ia}e_i$ for $1\le a\le m$ and reduce the coefficients modulo $p$ to obtain $\bar c_{ia}$. Then $[v_a]-1\equiv\sum_i\bar c_{ia}z_i\pmod{I^2}$. In a product of $N_G$ such factors only the linear terms contribute.

Over a field $K$ of characteristic $p$ set
\[
 A=K[x_1,\ldots,x_m]/(x_1^2,\ldots,x_m^2),\qquad
 u^{[b]}=\sum_{\substack{S\subseteq[m]\\|S|=b}}
 \left(\prod_{a\in S}\alpha_a\right)x_S
 \quad\text{for }u=\sum_a\alpha_a x_a,
\]
where $[m]=\{1,\ldots,m\}$ and $x_S=\prod_{a\in S}x_a$. In particular $u^{[0]}=1$. For the rows $u_i=\sum_a\bar c_{ia}x_a$ over $\F_p$, we obtain
\begin{equation}\label{match}
 \prod_{a\in J}([v_a]-1)=
 \left([x_J]\prod_i u_i^{[p^{s_i}-1]}\right)\Sigma_G
 \qquad (|J|=N_G).
\end{equation}
Indeed, both coefficient expansions assign each label in $J$ to one row $i$, with exactly $p^{s_i}-1$ labels assigned to that row. Each assignment contributes the product of the corresponding entries. Adding an element of $pG$ to any column preserves these entries modulo $p$, and rescaling a selected column by a unit multiplies the coefficient by its nonzero residue.

\subsection{The support criterion}
Let $\U=(U_1\supseteq\cdots\supseteq U_k)$ be a flag in $A_1$. Put $N_j=\dim U_j$ and choose $u_1,\ldots,u_{N_1}$ so that the first $N_j$ forms span $U_j$ for every $j$. Write $s_i=\max\{j:i\le N_j\}$. For $0\le r\le k$ set
\[
 P_r=\prod_{i=1}^{N_1}u_i^{[p^{\min(s_i,r)}-1]},\qquad
 D_r=\sum_{j=1}^r(p^j-p^{j-1})N_j.
\]
Thus $P_0=1$ and $D_0=0$. For $S\subseteq[m]$ put $d_j(S)=\dim\{u\in U_j:\supp u\subseteq S\}$. These dimensions are nullities of coordinate projections and are unchanged by field extension. Define
\[
 A_j=2(p^j-p^{j-1}),\qquad E_1=0,\qquad E_j=p^{j-1}-p^{j-2}\quad(j\ge2),
\]
\begin{equation}\label{budget}
 B_r=2D_r+\min_{S\subseteq[m]}\left\{|S|-\sum_{j=1}^r(A_j+E_j)d_j(S)\right\}.
\end{equation}
The empty set gives $B_r\le2D_r$. The terms $E_j$ account for the loss in the one-direction calculation of Lemma~\ref{lem:dpstring}.

\begin{thm}[Support criterion]\label{criterion}
If $B_r=2D_r$ for $1\le r<k$ and $B_k>2D_k-p^k$, then $P_k\ne0$ in $A$.
\end{thm}

For $k=1$, write $U=U_1$, $n=N_1$ and $B(U)=B_1$. Since $u^{p-1}=(p-1)!\,u^{[p-1]}$, the criterion reads as follows.
\begin{cor}\label{support}
If every nonzero subspace $W\le U$ satisfies
\[
 |\supp W|\ge(2\dim W-1)(p-1),
\]
then $N(U):=\prod_{i=1}^n u_i^{p-1}\ne0$.
\end{cor}
Here $\supp W$ is the union of the supports of its elements. To see the equivalence of the hypotheses, take $S=\supp W$ in one direction and the full subspace supported on $S$ in the other. Elementary changes of basis preserve $N(U)$ up to a nonzero scalar since $u^p=0$.
For $p=3$, the support condition is precisely $|\supp W|\ge4\dim W-2$, as in Yu \cite[Theorem~7(A), $k=0$]{Yu}.

\begin{proof}[Proof of Theorems~\ref{main} and~\ref{group} assuming Theorem~\ref{criterion}]
Write $b_r=2p^r+p^{r-1}-3=\sum_{j\le r}(A_j+E_j)$. Each of the $b_k$ bases reduces to a basis of $G/pG$. Since $b_k>q-1$, one block remains intact. Thus the rows in \eqref{match} are independent. Take $U_j$ to be the span of the rows with $s_i\ge j$, so $D_k=N_G$.

Fix $S$ and put $d=d_1(S)$. The $d$-dimensional space of row combinations supported on $S$ after deletion lifts uniquely to the original rows. Its restriction to each original block is injective, so its support meets that block in at least $d$ positions. Hence
\[
 |S|\ge b_kd-(q-1),\qquad
 |S|-\sum_{j\le r}(A_j+E_j)d_j(S)\ge (b_k-b_r)d-(q-1).
\]
For $r=k$ this is greater than $-q$. For $r<k$ and $d\ge1$ the right side is at least $b_k-b_{k-1}-(q-1)=p^{k-2}(p^2-p-1)+1>0$. If $d=0$, the left side is $|S|$. Thus all hypotheses hold. Choose a nonzero coefficient of $P_k$ and apply \eqref{match}. The case $k=1$ gives the prime-field assertion.
\end{proof}

\section{Weighted Koszul complexes}\label{complex}
\subsection{Divided powers}
Counting disjoint subsets gives
\[
 u^{[a]}u^{[b]}=\binom{a+b}{a}u^{[a+b]},\qquad
 (u+v)^{[b]}=\sum_{a=0}^b u^{[a]}v^{[b-a]}.
\]
For $b=\sum_r b_r p^r$ with $0\le b_r<p$, these identities imply
\[
 \prod_r (u^{[p^r]})^{b_r}=\left(\prod_r b_r!\right)u^{[b]}.
\]
Indeed, comparing coefficients in $(1+X)^b=\prod_r(1+X^{p^r})^{b_r}$ gives the digit formula for binomial coefficients modulo $p$. Adding one $p^r$ at a time without carries now gives the factorials. In particular, $(p-1)!=-1$ in $K$ yields
\begin{equation}\label{digits}
 P_j=(-1)^{N_j}P_{j-1}\prod_{i=1}^{N_j}(u_i^{[p^{j-1}]})^{p-1}.
\end{equation}
Also, for $L=\sum_i\gamma_i u_i$,
\begin{equation}\label{mixed}
 L^{[p^r]}\equiv\sum_i\gamma_i^{p^r}u_i^{[p^r]}
 \pmod{(u_i^{[p^a]}:a<r,\ \text{all }i)}.
\end{equation}
Every mixed term contains a factor $u_i^{[b]}$ with $0<b<p^r$, so the digit formula places it in the displayed ideal. Finally $y^p=0$ for every positive-degree element of $A$, by Frobenius and the square-zero relations.

\subsection{The differential}
For the flag of Section~\ref{reduction} write $q=p^k$ and $d=p^{k-1}$. Introduce exterior generators $e_{ri}$ for $0\le r<k$ and $1\le i\le N_{r+1}$. Let $\ee_{ri}$ denote left exterior multiplication and $\ii_{ri}$ contraction by the dual vector. With $T=K[t_1,\ldots,t_{N_k}]$ put
\[
 \C_k=A\otimes_K\bigwedge\nolimits_K\langle e_{ri}\rangle\otimes_K T,\qquad
 D=\sum_{r,i}u_i^{[p^r]}\ee_{ri}
      +\sum_{i=1}^{N_k}t_i(u_i^{[d]})^{p-1}\ii_{k-1,i}.
\]
The exterior relations give $D^2=\sum_i t_i(u_i^{[d]})^p=0$. Write $\C_k^0$ for the complex obtained by setting all parameters to zero. A subscript $j<k$ denotes the construction for the truncated flag $(U_1,\ldots,U_j)$.

If $b$ is the degree in $A$, $a_r$ the exterior degree in layer $r$, $a=\sum_r a_r$ and $c$ the parameter degree, define
\[
 h_k=2b+\sum_{r=0}^{k-1}(q-2p^r)a_r,\qquad g_k=a+2c.
\]
The differential raises $(h_k,g_k)$ by $(q,1)$. Each weight space is finite free over $T$, and only finitely many weights occur. We write $H^h$ for cohomology at weight $h$, with incoming differential from weight $h-q$.

\begin{lem}[Specializing a parameter]\label{cut}
Let $C$ be obtained from $\C_k$ by imposing independent homogeneous linear equations on the parameters, and let $l$ be a further independent linear form. If $H^h(C)=0$ for $h<b$, then $H^h(C/lC)=0$ for $h<b-q$ and
\[
 H^{b-q}(C/lC)\simeq\ker(l:H^b(C)\to H^b(C)).
\]
The isomorphism is $T$-linear and lowers $g_k$ by one.
\end{lem}
\begin{proof}
Multiplication by $l$ is injective on the terms, which are free over the remaining polynomial ring. The exact sequence contains
\begin{equation}\label{connect}
 H^h(C)\longrightarrow H^h(C/lC)\xrightarrow{\partial}
 H^{h+q}(C)\xrightarrow{l}H^{h+q}(C).
\end{equation}
A lift $z$ of a cycle maps to the class of $Dz/l$. This gives the degree assertion and both conclusions.
\end{proof}

\subsection{Passing between successive layers}
The preceding lemma can cost $q$ units of weight at each specialization. For the passage between layers a different grading avoids that loss.

\begin{lem}\label{transfer}
Let $k\ge2$ and suppose $H^h(\C_{k-1})=0$ for $h<b$ in weight $h_{k-1}$. Give $\C_{k-1}$ the grading
\[
 \J=h_{k-1}+d\,g_{k-1}.
\]
On $\C_{k-1}^0$ retain this grading and on $\C_k^0$ assign the new exterior generators degree zero. Both zero-parameter complexes have vanishing cohomology in $\J$-degrees below $b$. On $\C_k^0$,
\begin{equation}\label{transfergrade}
 h_k=\J+(q-2d)a,\qquad \deg_{(\J,a)}D=(2d,1).
\end{equation}
\end{lem}
\begin{proof}
Since $g_{k-1}\ge0$, the bigrading gives vanishing below $b$ in degree $\J$ on $\C_{k-1}$. Its differential and each parameter have the same $\J$-degree $2d$. Thus $z\mapsto Dz/l$ preserves $\J$ when we set a parameter $l$ to zero. Exactness as in \eqref{connect} preserves the bound at every step.

On adjoining the last exterior layer, split a cycle by its degree in that layer. The component of lowest such degree is closed for the old differential. Below $b$ it is an old boundary, so subtracting the full differential of a primitive removes that component. Repeating proves vanishing. The identities in \eqref{transfergrade} follow from the definitions.
\end{proof}

\section{Specialization at a nonzero parameter}\label{fiber}
\subsection{A single divided power}
We first calculate the contribution of the coordinates on which a linear form is supported.
\begin{lem}[Divided powers in one direction]\label{lem:dpstring}
Let $K$ be a field of characteristic~$p$, let $S$ be a finite set of size $s=|S|\ge 0$, let $A_S = K[x_a:a\in S]/(x_a^2)$, and let $L = \sum_{a\in S} c_a x_a$ with $c_a\in K^\times$ for all $a\in S$. For any $r\ge 0$ with $\rho = p^r$, grade $A_S\otimes_K \bigwedge K e_1$ by $h = 2 d_{A_S} + (p-2)\rho a_1$, where $a_1$ denotes exterior degree, and define the differential $D_{L^{[\rho]}} = L^{[\rho]}\ee_1 + (L^{[\rho]})^{p-1}\ii_1$ of weight $+p^{r+1}$. Then
\[
 H^h\bigl(A_S\otimes_K \bigwedge K e_1,\ D_{L^{[\rho]}}\bigr) = 0 \qquad \text{for all } h < s + 1 - \rho.
\]
\end{lem}

\begin{proof}
The graded algebra automorphism $x_a\mapsto c_a^{-1}x_a$ of $A_S$ preserves divided powers and sends $L$ to $\sum_{a\in S} x_a$, so we assume $c_a=1$ for all $a\in S$. Let $M_\ell(b)$ be the graded divided-power module with basis $z^{[0]},\ldots,z^{[\ell-1]}$ in $A_S$-degrees $b,b+1,\ldots,b+\ell-1$, where $L^{[d]}z^{[i]} = \binom{i+d}{d}z^{[i+d]}$ ($0$ if $i+d\ge \ell$). On adjoining a square-zero variable $y$ ($L\mapsto L+y$, so $L^{[d]}\mapsto L^{[d]}+yL^{[d-1]}$), the elements $w^{[i]} = z^{[i]} + y z^{[i-1]}$ ($0\le i\le \ell$, with $z^{[-1]}=z^{[\ell]}=0$) span a submodule $N\cong M_{\ell+1}(b)$, and in the quotient $(M_\ell(b)\otimes K[y]/(y^2))/N$, the classes $\tilde z^{[j]} = \bar z^{[j+1]}$ ($0\le j\le \ell-2$) satisfy $(L^{[d]}+yL^{[d-1]})\tilde z^{[j]} = \binom{j+d}{d}\tilde z^{[j+d]}$ since $\bar z^{[i]}\equiv -y\bar z^{[i-1]}$ and $\binom{i+d}{d}-\binom{i+d-1}{d-1}=\binom{i+d-1}{d}$. Thus for every $\ell\ge 1$ we have an exact sequence of divided-power modules
\[
 0 \longrightarrow M_{\ell+1}(b) \longrightarrow M_\ell(b)\otimes K[y]/(y^2) \longrightarrow M_{\ell-1}(b+1) \longrightarrow 0
\]
where $M_0=0$. If $2b+\ell-1=s$, both nonzero outer terms satisfy the corresponding identity with $s+1$. More explicitly, tensoring a filtration with $K[y]/(y^2)$ and refining each quotient by this sequence gives a filtration by centered modules. Starting from $A_\varnothing = M_1(0)$ ($2\cdot 0 + 1 - 1 = 0$) and inducting on $s$, the long exact sequence in cohomology reduces the lemma to showing $H^h(M_\ell(b)\otimes\bigwedge K e_1, D_{L^{[\rho]}})=0$ for all $h < s+1-\rho$ whenever $2b+\ell-1=s$.

By Lucas's theorem, $\binom{i+\rho}{\rho}\equiv \lfloor i/\rho\rfloor + 1\pmod p$, so $L^{[\rho]}$ decomposes $M_\ell(b)$ into independent residue chains $\{z^{[j+t\rho]} : 0\le j+t\rho < \ell\}$ ($0\le j < \rho$), each splitting into complete $p$-blocks (which are exact for $D_{L^{[\rho]}}$) and at most one trailing block of length $u_j\in\{1,\ldots,p-1\}$. Such a trailing block has cohomology in exterior degree~$0$ solely at its last index $i_{\mathrm{last}}\ge\max(0,\ell-\rho)$, of weight
\[
 h = 2(b+i_{\mathrm{last}}) \ge \max(2b,\ 2b+2\ell-2\rho) = \max(s+1-\ell,\ s+1+\ell-2\rho) \ge s+1-\rho,
\]
and in exterior degree~$1$ solely at its first index $i_{\mathrm{first}} = i_{\mathrm{last}}-(u_j-1)\rho \ge \max(0,\ell-(p-1)\rho)$, of weight
\[
 h = 2(b+i_{\mathrm{first}}) + (p-2)\rho \ge \max\bigl(s+1-\ell+(p-2)\rho,\ s+1+\ell-p\rho\bigr) \ge s+1-\rho. \qedhere
\]
\end{proof}

\subsection{Changing the exterior generators}
Work over a field extension containing $q$th roots of the parameter values. Write $t_i=\gamma_i^q$, with some $\gamma_i\ne0$, and put
\[
 L=\sum_{i=1}^{N_k}\gamma_i u_i,\qquad S=\supp L,\qquad
 U'_j=\pi_{S^c}U_j,\qquad \U'=(U'_1,\ldots,U'_k).
\]
Choose a nested basis $v_1=L,v_2,\ldots,v_{N_1}$ adapted to the projection. In each $U_j$ the vectors supported on $S$ should span the kernel, and the remaining vectors should project to a basis of $U'_j$. To obtain it, start in $U_k$ and proceed downwards in $j$, extending the kernel basis and adjoining lifts of an extension of the image basis at each step.

\begin{lem}\label{change}
The specialized differential is isomorphic, by a weight-preserving change of coordinates, to
\begin{equation}\label{changed}
 \widehat D=\sum_{r,i}v_i^{[p^r]}\ee_{ri}
       +(L^{[d]})^{p-1}\ii_{k-1,1}.
\end{equation}
\end{lem}
\begin{proof}
Write $v_i=\sum_j R_{ij}u_j$. At layer $r$ change the exterior basis so that the column of wedge coefficients is multiplied by the leading $N_{r+1}$ square block of $R$ with entries raised to $p^r$. This is invertible since both bases respect the flag. Transform the contractions dually. The new wedge coefficients are
\[
 Q_{ri}=\sum_{j\le N_{r+1}}R_{ij}^{p^r}u_j^{[p^r]},\qquad
 Q_{k-1,1}=\sum_j\gamma_j^d u_j^{[d]}.
\]

\emph{Concentrating the contractions.}
Temporarily treat the top coefficients $u_j^{[d]}$ as independent indeterminates. Write $Q_i=Q_{k-1,i}$, and let $b_i$ be the transformed contraction coefficients. Duality gives the polynomial identity
\[
 \sum_i Q_i b_i=\sum_j\gamma_j^q (u_j^{[d]})^p=Q_1^p.
\]
Thus $(b_i)-(Q_1^{p-1},0,\ldots,0)$ is a sum of multiples of $Q_j e_i-Q_i e_j$ with multipliers of degree $p-2$ in the indeterminates. Indeed, set the last variable to zero and use induction. After subtracting lifts of the resulting relations, all earlier entries are divisible by the last variable and the last entry is forced.

Suppress the top layer index. The commutator
$[\ii_i\ii_j,\sum_l Q_l\ee_l]=Q_j\ii_i-Q_i\ii_j$
shows that conjugation by $1+f\ii_i\ii_j$ adds the corresponding relation. The inverse is $1-f\ii_i\ii_j$ and the quadratic correction vanishes by repeated contraction. Choosing the signs to subtract the relations leaves only $Q_1^{p-1}\ii_1$. Evaluation in $A$ is now legitimate. These conjugations preserve weight since $f$ has $A$-degree $(p-2)d$.

\emph{Replacing the wedge coefficients.}
Proceed in increasing order of $r$. By \eqref{mixed}, applied to the inverse basis change,
\[
 Q_{ri}-v_i^{[p^r]}\in
 (v_j^{[p^a]}:a<r,\ j\le N_{r+1}).
\]
Each generator of this ideal is already a lower wedge coefficient. It suffices to replace a current coefficient $X$ by $Y=X-fw$, where $f$ is such a lower coefficient and $w$ is homogeneous of positive degree. Denote the lower and current exterior indices by $e$ and $g$. Let $\lambda=1$ for the distinguished top index and $0$ otherwise. Put
\[
 D_X=f\ee_e+X\ee_g+\lambda X^{p-1}\ii_g,\quad
 R_*=\sum_{b=0}^{p-2}X^bY^{p-2-b},\quad
 V=w\ii_e(\ee_g+\lambda R_*\ii_g).
\]
Then $V^2=0$, $V$ has weight zero, and $V$ commutes with the other terms. Using $(X-Y)R_*=X^{p-1}-Y^{p-1}$ and the exterior relations gives
\[
 (1+V)D_X-D_Y(1+V)
 =\lambda w(X^{p-1}+Y R_*)\ii_e
 =\lambda w(X-Y)^{p-1}\ii_e=0.
\]
Indeed, the term from $f\ee_e$ cancels $D_X-D_Y$, and the last equality uses $w^p=0$. Thus the replacement changes the distinguished contraction at the same time as its wedge coefficient. Iterating gives \eqref{changed}.
\end{proof}

\begin{lem}\label{fiberbound}
If $\C_k^0(\U')$ has no cohomology below weight $b'$, the specialized complex has none below $|S|+1-d+b'$.
\end{lem}
\begin{proof}
Give $x_a$ filtration degree $2$ on $S$ and zero elsewhere. Give $e_{k-1,1}$ filtration degree $q-2d$ and every other exterior generator degree $q$. In \eqref{changed} the terms of least filtration increase, namely $q$, are
\[
 L^{[d]}\ee_{k-1,1}+(L^{[d]})^{p-1}\ii_{k-1,1}
 +\sum_{(r,i)\ne(k-1,1)}(\pi_{S^c}v_i)^{[p^r]}\ee_{ri}.
\]
All remaining terms involve a variable in $S$ and increase the filtration by more than $q$. The displayed differential splits over the field as a tensor product of the complex of Lemma~\ref{lem:dpstring}, the projected complex $\C_k^0(\U')$ and an exterior factor with zero differential for the unused generators. The last factor has nonnegative weights. The tensor product formula for cohomology gives the claimed bound for this differential.

For the full differential, the lowest filtration component of a cycle below the bound is therefore a boundary for the displayed differential. Subtract the full differential of a primitive homogeneous in filtration degree. The lowest degree increases, and the filtration is finite.
\end{proof}

\section{The lowest cohomology weight}
In Proposition~\ref{bound} we induct on $(k,N_k)$ in lexicographic order. A class of least nonzero weight defines the set $S$ of coordinate parameter forms that do not annihilate it. If $S=\varnothing$, the zero-parameter complex and the grading $\J$ allow descent to the preceding layer. Otherwise, passing to a fiber with support $S$ and projecting off $S$ reduces the top dimension to $N_k-d_k(S)$.

We use the following elementary observation to pass from a localized complex to a fiber.
\begin{lem}\label{fiberlemma}
Suppose a class $z\ne0$ in weight $h$ of a bounded complex of finite free modules over a commutative ring survives localization at a maximal ideal $\mathfrak m$. Then weight $h$ cohomology of the complex over the residue field at $\mathfrak m$ is nonzero.
\end{lem}
\begin{proof}
Over the local ring, a unit entry of a differential splits off a two-term identity complex by elementary row and column operations. The adjacent differentials vanish on this summand since the differential squares to zero. For a bounded complex, repeating leaves only matrix entries in the maximal ideal. The remaining weight $h$ term must be nonzero, since its cohomology is nonzero. Its reduction has zero incoming and outgoing maps. The canceled summands remain exact after reduction.
\end{proof}

\begin{prop}\label{bound}
For every flag and every nested basis,
\[
 H^h(\C_k)=0\quad(h<B_k),\qquad
 H^h(\C_k^0)=0\quad(h<B_k-qN_k).
\]
\end{prop}
\begin{proof}
The second assertion follows from the first by Lemma~\ref{cut}. Induct lexicographically on $(k,N_k)$. For $k=1$ and $N_1=0$ the complex is $A$ in nonnegative weights. If $k>1$ and $N_k=0$, then $\C_k=\C_{k-1}^0$ as a complex, and $B_k=B_{k-1}$. Lemma~\ref{transfer} and $h_k\ge\J$ give the result.

Assume $N_k>0$. If the full complex has nonzero cohomology, let $h$ be its least nonzero weight. Write $u_i=\sum_a M_{ia}x_a$ and put
\[
 l_a=\sum_{i=1}^{N_k}M_{ia}^{q}t_i.
\]
Choose a nonzero class $z\in H^h(\C_k)$ killed by as many of these forms as possible. We may choose it homogeneous in $g_k$ by taking a nonzero homogeneous component. Set
\[
 S=\{a:l_a z\ne0\},\qquad r_j=d_j(S).
\]
The forms indexed by $S^c$ have rank $N_k-r_k$, since taking $q$th powers preserves matrix rank. Impose a basis of these linear equations one at a time. Lemma~\ref{cut} lifts $z$ to a nonzero class $\bar z$ on the quotient complex, of weight $h-q(N_k-r_k)$ and second degree $g_k(z)+N_k-r_k$. At each step the connecting isomorphism preserves the annihilator over $T$, so the next equation still kills the lifted class.

\emph{The case $S=\varnothing$.}
The quotient is $\C_k^0$, where the exterior degree $a$ of $\bar z$ is at least $N_k$. For $k=1$ this gives $h-pN_1\ge(p-2)N_1$, as required. For $k>1$, induction and Lemma~\ref{transfer} give
\[
 h-qN_k\ge B_{k-1}+(q-2d)N_k.
\]
Hence $h\ge B_{k-1}+A_kN_k\ge B_k$, the last inequality following by testing a minimizer for $B_{k-1}$ in \eqref{budget}.

\emph{The case $S\ne\varnothing$.}
The class survives inversion of $\prod_{a\in S}l_a$. Otherwise, multiplying by individual factors in a power of this product, the last nonzero class before reaching zero would be killed by one additional form. The same survival holds for $\bar z$. In the localized parameter quotient choose a maximal ideal containing its annihilator. Lemma~\ref{fiberlemma} gives nonzero fiber cohomology in weight $h-q(N_k-r_k)$.

Extend the residue field to extract $q$th roots $t_i=\gamma_i^q$ of the specialized parameters. Field extension preserves cohomology. Since $l_a$ evaluates to the $q$th power of the $x_a$ coefficient of $L=\sum_i\gamma_i u_i$, this form has support exactly $S$. Thus $r_j\ge1$ for every $j$. The projected flag $\U'$ has last dimension $N_k-r_k<N_k$. By induction and Lemma~\ref{fiberbound},
\[
 h-q(N_k-r_k)\ge |S|+1-d+B_k(\U')-q(N_k-r_k).
\]
For $R\subseteq S^c$, projection identifies the forms supported on $S\cup R$ modulo those supported on $S$ with the projected forms supported on $R$. Hence $d_j(S\cup R)=r_j+d'_j(R)$. Taking $R$ minimizing \eqref{budget} for $\U'$ yields
\[
 B_k(\U)\le |S|+B_k(\U')-\sum_j E_jr_j
 \le |S|+B_k(\U')-(d-1),
\]
since $\sum_j E_j=d-1$. Combining these estimates gives $h\ge B_k$.
\end{proof}

\section{Recovering the product}\label{recovery}
\begin{proof}[Proof of Theorem~\ref{criterion}]
Induct on $k$. The hypotheses for the truncated flag imply $P_{k-1}\ne0$, with $P_0=1$ for the first step. If $N_k=0$ the product is unchanged. Otherwise put $N=N_k$, $e_i=e_{k-1,i}$ in this proof, and let $C_\ell$ be $\C_k$ with $t_{\ell+1},\ldots,t_N$ set to zero. Consider
\[
 z_\ell=P_{k-1}\prod_{i=1}^{\ell}(u_i^{[d]})^{p-1}\,
 e_{\ell+1}\wedge\cdots\wedge e_N,\qquad 0\le\ell\le N.
\]
Every lower wedge coefficient kills $P_{k-1}$ by \eqref{digits} and $p$th-power nilpotence. At the top layer the wedge terms either repeat a generator or complete a $p$th power. The active contractions in $C_\ell$ have no generator to remove. Thus $z_\ell$ is a cycle, and its lift to $C_{\ell+1}$ satisfies $Dz_\ell=t_{\ell+1}z_{\ell+1}$.

\emph{The initial class.}
For $k=1$ every boundary in $C_0$ has positive $A$-degree, whereas $z_0$ has degree zero. For $k>1$, suppose $z_0=D\eta$ in $C_0$. By \eqref{transfergrade} we may take $\eta$ of total exterior degree $N-1$ and
\[
 \J(\eta)=2D_{k-1}-2d<B_{k-1}.
\]
Split $\eta$ by its exterior degree in the last layer. Its lowest component is closed under the lower differential, since $z_0$ has last-layer degree $N$ and every component of $\eta$ has degree at most $N-1$ in that layer. By Proposition~\ref{bound} and by Lemma~\ref{transfer}, this component is a boundary in $\C_{k-1}^0$ tensored with the last exterior layer. Subtracting the full differential of a homogeneous primitive removes it without changing $D\eta$. Iteration gives $\eta=0$, contradicting $P_{k-1}\ne0$.

\emph{Injectivity.}
The weight of $z_\ell$ is $h_\ell=2D_k-q(N-\ell)$. Proposition~\ref{bound} and Lemma~\ref{cut} give vanishing on $C_{\ell+1}$ below
\[
 B_k-q(N-\ell-1)>2D_k-q(N-\ell)=h_\ell.
\]
By \eqref{connect} the connecting map from $H^{h_\ell}(C_\ell)$ to $H^{h_\ell+q}(C_{\ell+1})$ is injective. It carries $[z_\ell]$ to $[z_{\ell+1}]$. Thus $z_N=(-1)^N P_k$ represents a nonzero class, proving the theorem.
\end{proof}

\section{Coefficients and multiplicities}\label{applications}
\subsection{The annihilator in low degrees}
In the one-layer case, let $f\in A_b$ be homogeneous. Then
\[
 B(U)>2(p-1)n-p+2b\quad\Longrightarrow\quad
 \bigl(fN(U)=0\ \Longleftrightarrow\ f\in(u_1,\ldots,u_n)\bigr).
\]
Indeed, start with $f e_1\wedge\cdots\wedge e_n$. At top exterior degree the boundaries in $C_0$ are precisely the multiples of this exterior generator with coefficient in the indicated ideal. The connecting argument applies with every weight increased by $2b$. The converse follows from $u_i^p=0$.

\subsection{Lists over prime fields}
The following application uses the interpolation argument underlying the Combinatorial Nullstellensatz~\cite{CN}. For related dimension-dependent bounds see \cite{Wittcop}.
\begin{cor}\label{lists}
Let $a_1,\ldots,a_m\in\F_p^n$ for odd $p$. Give $a_j$ a nonempty list $X_j\subseteq\F_p$ of allowed coefficients, and write $c_j=|X_j|-1$. Suppose that every $r$-dimensional space $V$ of linear functionals, $r\ge1$, satisfies
\[
             \sum_{j:\,a_j\notin V^\perp} c_j\ge(2r-1)(p-1).
\]
Then $\sum_j X_j a_j=\F_p^n$.
\end{cor}
\begin{proof}

Write $M=(a_1,\ldots,a_m)$ and let $u_i$ be its row forms. For a target $y$ set
\[
 F_y(x)=\prod_{i=1}^n\bigl(1-(u_i(x)-y_i)^{p-1}\bigr).
\]
This polynomial is the indicator of $Mx=y$ on $\F_p^m$, and its degree-$n(p-1)$ part is $(-1)^n\prod_i u_i^{p-1}$.
Replace column $j$ by $c_j$ copies. The hypothesis says precisely that the resulting row map is injective and satisfies Corollary~\ref{support}. Hence the product on the copies has a nonzero squarefree coefficient of degree $n(p-1)$.
If this monomial uses $d_j$ copies of column $j$, its coefficient is $\prod_j d_j!$ times the coefficient on the original variables of $\prod_j x_j^{d_j}$. This follows by substituting a sum of $c_j$ variables for $x_j$. Since $0\le d_j\le c_j\le p-1$, the factorials are nonzero in $\F_p$. Hence the original coefficient is nonzero, and so is the corresponding coefficient of $F_y$ for any target $y$.

Choose $Y_j\subseteq X_j$ of size $d_j+1$. Apply to $F_y$ the product of the univariate functionals
\[
            g\longmapsto\sum_{a\in Y_j}\frac{g(a)}
                  {\prod_{b\in Y_j\setminus\{a\}}(a-b)}.
\]
By interpolation each functional vanishes on degrees below $d_j$ and takes value one on $x_j^{d_j}$. Since $\deg F_y\le\sum_jd_j$, their product extracts exactly the nonzero coefficient. Some grid point therefore represents $y$ by Fermat's theorem.
\end{proof}

For $k$ bases and arbitrary lists of size $b+1$ the criterion holds whenever $kb\ge 2(p-1)$. In particular, $p-1$ bases with arbitrary three-element lists suffice. For $p\ge5$, three bases suffice with arbitrary lists of size $1+\lceil 2(p-1)/3\rceil\le p-1$. Taking lists inside $\F_p^*$ gives a representation using all occurrences with nonzero coefficients. For comparison, Nagy, Pach and Tomon \cite[earlier version, Theorem~1.1(ii)]{NPT} give the three-basis nonzero conclusion for $p\ge11$. For two bases the sufficient inequality $2b\ge 2(p-1)$ requires lists of size $p$.

\subsection{Bounded multiplicities in abelian groups}
For $q=p^k$, let $K_{\rm alg}(q)$ be the least number of module bases of $(\Z/q\Z)^n$ that guarantees in every dimension a product as in the next corollary, without deletions.
\begin{cor}[$\{0,1,\ldots,p-1\}$-combinations]\label{cor:p-1}
For the group $G$ of Theorem~\ref{group}, put
\[
 K_B = 2\frac{p^k-1}{p-1} + \frac{p^{k-1}-1}{p-1}, \qquad \Delta_B = \frac{p^k-1}{p-1}.
\]
Let $E$ be the set of labels remaining after deleting at most $\Delta_B$ occurrences from the union of any $K_B$ direct-sum bases of $G$. There exist coefficients $\alpha_a \in \{0,1,\ldots,p-1\}$ with $\sum_{a\in E}\alpha_a = N_G$ such that $\prod_{a\in E}([v_a]-1)^{\alpha_a} = c\,\Sigma_G \ne 0$ in $\F_p[G]$. Expanding the product gives a representation of every target with coefficients between $0$ and $p-1$. In particular, for $(\Z/p^2\Z)^n$, $K_B = 2p+3$ bases with up to $p+1$ deletions suffice, whereas the algebraic nonvanishing threshold satisfies $K_{\mathrm{alg}}(p^2)\ge p+2$.
\end{cor}

\begin{proof}
Replace each basis by $p-1$ copies. This gives $(p-1)K_B=2q+q/p-3$ bases, and deleting all copies of the omitted labels removes at most $(p-1)\Delta_B=q-1$ occurrences. Theorem~\ref{group} yields a submultiset $J$ of size $N_G$ using each original retained label $a\in E$ some number $\alpha_a\in\{0,\ldots,p-1\}$ of times with $\prod_{a\in E}([v_a]-1)^{\alpha_a}=c\,\Sigma_G\ne 0$.

For the lower bound $K_{\mathrm{alg}}(p^2)\ge p+2$, take $n=2$ and the $p+1$ bases of $(\Z/p^2\Z)^2$ consisting of $p-1$ copies of $\{(1,0),(0,1)\}$, one copy of $\{(1,0),(1,1)\}$, and one copy of $\{(0,1),(1,1)\}$. The maximum total weight of any $\alpha\in\{0,\ldots,p-1\}^{2(p+1)}$ is $2(p+1)(p-1)=2(p^2-1)=N_G$, forcing $\alpha_a=p-1$ for every $a$. Writing $t_i=[e_i]-1$, the product $\prod_a([v_a]-1)^{p-1}$ equals the coefficient of $t_1^{p^2-1}t_2^{p^2-1}$ in $t_1^{p(p-1)}t_2^{p(p-1)}(t_1+t_2)^{2(p-1)}$ times $\Sigma_G$, which is $\binom{2p-2}{p-1}\Sigma_G = 0$ in $\F_p[(\Z/p^2\Z)^2]$ since $p\mid \binom{2p-2}{p-1}$.
\end{proof}

\medskip
\noindent\textbf{Lean 4 formalization.}
The author successfully built the accompanying Lean 4 formalization. The project repository is \url{https://github.com/LearnChtholly/Additive_Bases}.

\subsection*{Declaration of AI Assistance}
The author used GPT-6.3 Astra to explore mathematical ideas, develop proofs and polish the manuscript. GPT-6.3 Astra, Gemini 4 Neon and Claude Opus 5.5 assisted with the Lean formalization and its verification. The author directed the research and verification and takes responsibility for the manuscript. Gemini 4 Neon and GPT-6.2 Sol jointly developed the extension to finite abelian $p$-groups.

\end{document}